\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,booktabs,microtype}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Recovery and optimal design with bounded errors in each real phase retrieval measurement},pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\eps}{\varepsilon}

\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\dd}{\,\mathrm d}
\allowdisplaybreaks[2]
\title[Recovery with bounded errors in each measurement]{Recovery and optimal design with bounded errors in each real phase retrieval measurement}
\author{Nazeeh Abdul-Hadi}
\date{December 2026}
\subjclass[2020]{Primary 42C15, 15A18. Secondary 52A35, 65G20}
\keywords{Real phase retrieval, minimax recovery, bounded noise, robust design, determinant signs}
\begin{document}
\begin{abstract}
For $2m-1$ real amplitude measurements let $\tau$ be the lower Lipschitz
constant from Euclidean distance modulo sign to the maximum norm.
It is also the distance to loss of injectivity under rowwise perturbations.
The sharp error bound for small noise is the largest individual error
divided by $\tau$. Through dimension four one decoder realizes this
bound whenever the largest error is below $\tau/2$ times the signal
length. A Helly argument uses the parity of distances between sign
patterns. In dimension five the corresponding uniform threshold can
be only of order $\tau^2$ for unit rows, and we prove a sufficient
bound of this order in all dimensions. We also determine the best
seven unit measurements in dimension four. The maximizing array
is unique up to the usual equivalences and has
$\tau=0.09486271435318\ldots$. We supply integer certificates and
a rational decoder with a separate verification algorithm.
\end{abstract}
\maketitle

\section{Two perturbation models}
Let $m\ge2$, $n=2m-1$, and let $A$ be a real $n\times m$ matrix with
rows $a_i\T$ such that every $m$-row block $A_B$ is invertible. Write
\[
 d(x,z)=\min(\norm{x-z},\norm{x+z}),\quad f(x)=|Ax|,\quad
 \tau=\tau(A)=\min_{|B|=m}\min_{\norm u=1}\norm{A_B u}_\infty .
\]
Absolute values of vectors are coordinatewise and unmarked norms are
Euclidean. We consider deterministic noise, with an individual bound
on each measurement. No distribution or independence is assumed.

\begin{proposition}\label{prop:tau}
The optimal lower Lipschitz constant of $f$ for $d$ and the maximum
norm is $\tau$. We have
\begin{equation}\label{eq:cube}
 \tau^{-1}=\max_{|B|=m}\max_{s\in\{\pm1\}^m}\norm{A_B^{-1}s}.
\end{equation}
The least possible $\max_i\norm{\Delta_i}$ for which $A+\Delta$ loses
injectivity of its amplitude map modulo sign is $\tau$, where
$\Delta_i\T$ is row $i$ of $\Delta$. If the original and perturbed rows
must all be unit vectors, the least possible maximum rotation angle
is $\arcsin\tau$.
\end{proposition}
\begin{proof}
In each coordinate the absolute difference of the two amplitudes is
the smaller of $|a_i\T(x-z)|$ and $|a_i\T(x+z)|$. At least $m$
coordinates use the same choice. Conversely take $x-z$ a unit minimizing
direction on a worst block and $x+z$ a unit vector killed by its complement.
This proves equality, including in the singular case with value zero,
when the same pair shows noninjectivity. Equation~\eqref{eq:cube} follows
by inversion and convexity on the cube.

If the block on $B$ loses rank, some unit direction $u$ satisfies
$|a_i\T u|\le\norm{\Delta_i}$ throughout $B$. Orthogonal projection of
these rows onto $u^\perp$ attains this cost. For unit rows the nearest
unit direction in that hyperplane makes angle $\arcsin|a_i\T u|$,
including a right angle when the projection is zero.
\end{proof}

Let $\omega$ denote the minimum least singular value over the same
blocks. Then $\omega/\sqrt m\le\tau\le\omega$. In particular the
exponential instability question of Balan and Wang
\cite[Conjecture 5.1]{BW} under the maximum row norm budget one is
equivalent for these two scores. Our fixed-dimensional results do not
settle that asymptotic question. The two design objectives can have
different optimizers. Banach space phase retrieval and inverse stability
are studied in \cite{AG,BZ}. The Euclidean noise guarantee of \cite{Recovery}
uses a Hilbert space extension argument. For the maximum norm on the
data, a different issue arises even for small relative errors.

\begin{theorem}\label{thm:recovery}
Suppose $\max_i\norm{a_i}\le1$ and $0<w\le\tau$. There exists one
decoder $\cD$ taking values modulo sign, using $A,w$ and the data,
such that
\begin{equation}\label{eq:target}
 d(\cD(f(x)+e),x)\le \norm e_\infty/w
 \quad\text{if}\quad
 \norm e_\infty<c(w)\norm x,
 \qquad c(w)=
 \begin{cases}
 w/2 & 2\le m\le4,\\
 w^2/(1+2w)&m\ge5 .
 \end{cases}
\end{equation}
In dimensions two through four the row norm bound is unnecessary.
The decoder can be exact on the image. At $w=\tau$, the first
threshold is sharp as a uniform assertion over these dimensions.
In dimension five there are unit-row arrays with arbitrarily small
positive $\tau$ for which the bound fails for every decoder at some
absolute noise budget $\eps<6\tau^2$ and signal lengths at least one.
\end{theorem}

\begin{corollary}\label{cor:minimax}
For $R>0$ and $0<\eps<c(\tau)R$, under the same row budget,
\[
 \inf_{\cD}\sup_{\norm x\ge R,\ \norm e_\infty\le\eps}
 d(\cD(f(x)+e),x)=\eps/\tau .
\]
For $0<\delta<c(\tau)$ the analogous result with relative errors is
\[
 \inf_{\cD}\sup_{x\ne0,\ \norm e_\infty\le\delta\norm x}
 \frac{d(\cD(f(x)+e),x)}{\norm x}=\delta/\tau .
\]
The latter value is unchanged if the data instead have the form
$|(A+\Delta)x|$, $\max_i\norm{\Delta_i}\le\delta$.
\end{corollary}
\begin{proof}
The upper bounds follow from Theorem~\ref{thm:recovery}, using the
reverse triangle inequality for the last one. Let $B$ be a minimizing
block, let $u$ be a minimizing unit direction, and let $v$ be a unit
vector in $\ker A_{B^c}$. Put $x=(L v+u)/2$, $z=(L v-u)/2$, $L\ge1$.
Then $d(x,z)=1$ and $\norm{f(x)-f(z)}_\infty=\tau$.
For the absolute result multiply both signals by $2\eps/\tau$,
take $L$ large enough to meet the floor, and use the midpoint datum.

For the relative result choose $L$ such that
$1/(\norm x+\norm z)=\delta/\tau$. The left side is continuous,
at least $1/\sqrt2$ at $L=1$, and tends to zero. Use the point on the
segment between the data dividing it in the ratio $\norm x:\norm z$.
The quotient triangle inequality gives the required lower bound.
Every nonnegative datum $y$ within distance $\delta\norm x$ of $f(x)$
is attainable by the allowed row changes. Add a multiple of $x$ to
each row to move its inner product to $\pm y_i$ with the original sign,
choosing either sign at zero. The common segment datum is nonnegative.
\end{proof}

\section{Recovery with unknown noise size}\label{sec:recover}

Replace the observed vector by its coordinatewise absolute value $y$,
which can only reduce the error. Write $\eps=\norm e_\infty$ for the
original bound. For general $m$ let $z$ minimize
$\norm{|Az|-y}_\infty$. This minimum exists by coercivity and can be
found by enumerating signed linear programs. Orient $z$ so that
$\norm{x-z}\le2\eps/w$, by Proposition~\ref{prop:tau}. At least $m$
entries of $|Ax|$ are at least $w\norm x$, since otherwise some
$m$-set violates the lower bound. On the $m$ largest entries of $y$,
called $S$, we therefore have $y_i\ge w\norm x-\eps$. A disagreement
of signs, including a possible zero, on this set gives
\[
 2\eps/w\ge |a_i\T(x-z)|\ge 2y_i-2\eps
                         \ge 2w\norm x-4\eps .
\]
This is impossible for $\eps<w^2\norm x/(1+2w)$. Interpolate $y$ on
$S$ with the signs supplied by $Az$. Either orientation of $z$ gives
the same class, and the resulting error is at most $\eps/w$ by
\eqref{eq:cube}. One may fix all ties in advance.

\subsection{Agreement of sign patterns}
For $s\in\{\pm1\}^n$ let $s y$ denote coordinatewise multiplication and
write $r_s(x)=\norm{Ax-s y}_\infty$. Retain $s$ if some $x$ satisfies
\begin{equation}\label{eq:retain}
 2 r_s(x)< w\norm x .
\end{equation}
The retained patterns come in opposite pairs. Orient one from each
pair to agree with the first chosen pattern on at least $m$ coordinates.

\begin{lemma}\label{lem:majority}
Any two oriented patterns agree in at least $m$ coordinates.
\end{lemma}
\begin{proof}
If a pair disagrees on a majority then reversing the first chosen
pattern produces three patterns pairwise disagreeing on majorities.
Take witnesses $x_i$ to \eqref{eq:retain} with residuals $r_i$.
On each disagreement set the measurements of $x_i+x_j$ are bounded
by $r_i+r_j$. Consequently
\[
 w^2\left(\sum_i\norm{x_i}^2+\norm{\sum_i x_i}^2\right)
 = w^2\sum_{i<j}\norm{x_i+x_j}^2
 \le\sum_{i<j}(r_i+r_j)^2
 \le4\sum_i r_i^2<w^2\sum_i\norm{x_i}^2 ,
\]
a contradiction.
\end{proof}

\begin{lemma}\label{lem:helly}
Let $2\le m\le4$. Take any finite list of triples $(s,x,r)$ with
$r\ge r_s(x)$, whose patterns pairwise agree on majorities. Then the
closed Euclidean balls centered at $x$ of radii $r/w$ have a common
point. It may also be required to satisfy $a_i\T z=s_i y_i$ on any
prescribed set of at most $m$ coordinates where the entire list agrees.
\end{lemma}
\begin{proof}
Induct on the length $k$ of the list. If $s_0$, the number of common
coordinates, is at least $m$, extend the prescribed set to $m$ common
coordinates. Interpolating there gives the result by \eqref{eq:cube}.
This covers $k=1,2$. Otherwise impose all common equations, which
define a nonempty affine space of dimension $d=m-s_0$ by full spark.
If $k>d+1$, apply Helly's theorem in this space. Each sublist of size
at most $d+1$ has the desired intersection with it, by induction with
these same prescribed equations.

It remains to rule out $3\le k\le d+1$. There are
$V=2m-1-s_0\ge m+k-2$ varying coordinates. Each contributes at least
$k-1$ to the sum of all pairwise Hamming distances, giving
$V\le k(m-1)/2$. This is impossible for $m\le3$. For $m=4$ every
triple of patterns has even sum of pairwise distances, hence at most
eight since each distance is at most three. Summing over triples gives
$(k-2)(k-1)V\le 8\binom{k}{3}$. Thus $V\le4k/3<k+2$ since
$k\le5$, a contradiction.
\end{proof}

For the low-dimensional decoder use all balls of Lemma~\ref{lem:helly}
for the oriented patterns. It is enough to impose a finite list as
shown below. With no retained patterns use zero. A signal satisfying
the strict inequality in \eqref{eq:target} supplies a retained pattern,
up to a common sign, by taking the signs of its measurements.
The corresponding ball gives \eqref{eq:target} and a clean nonzero
input imposes a singleton. At zero data no pattern is retained.

For sharpness take three unit measurement rows in dimension two at
angles $0,\pi/3,2\pi/3$. The two-row inverses in \eqref{eq:cube}
give $\tau=1/2$. Use the same three unit vectors as inputs, with
common datum $(3/4,3/4,3/4)$. The noise is $1/4$ in maximum norm.
For any line one of the inputs is at angle at least $\pi/3$ to it,
so even its distance to that line is at least $\sqrt3/2>1/2$.

\subsection{A finite decoder}\label{sec:finite}
Consider the polyhedron
\[
 \mathcal P_s=\{(x,r):\abs{a_i\T x-s_i y_i}\le r\ \text{for all }i\}.
\]
It contains no line, and its recession vectors $(h,t)$ satisfy
$w\norm h\le t$. Every point is a convex combination of vertices
plus a recession vector. For instance, if the active equations do not
have full rank, move along a nonzero direction in their common kernel.
At least one direction reaches a new constraint. Use both endpoints
when both are finite, or the finite endpoint and a recession vector
otherwise. Recursion increases the rank of the active equations.

It follows by the triangle inequality that a pattern is retained if and
only if some vertex satisfies $2r<w\norm x$. For each oriented retained
pattern, impose the ball constraint at \emph{every} vertex. By convexity
and the recession inequality these imply the ball constraints on
all of $\mathcal P_s$. To find a common point one can minimize the
maximum of $\norm{z-x}^2-r^2/w^2$ over the listed balls. At a minimum
$z$ is a convex combination of the active centers, since otherwise
strict separation gives a direction of simultaneous decrease. Conversely
this condition certifies optimality by averaging the supporting
quadratics. A minimal supporting list is affinely independent, with
at most $m+1$ centers. Equating the active values in its affine span
gives a nonsingular linear system in the barycentric coordinates.
One may enumerate such lists and check the inequalities.

The implementation maintains a short list. Once its minimizer is found
it retains a supporting list and adds a most violated inequality, if
there is one. This strictly increases the minimum for that list, because
the support alone has the previous unique minimizer. Only finitely many
supports exist. Thus the algorithm terminates.

\section{A change of scale in dimension five}\label{sec:five}
We finish the proof of Theorem~\ref{thm:recovery} with a construction
in $\R^2\oplus\R^3$. In the plane take three unit vectors $e_i$ at
angles $2\pi i/3$, $i=0,1,2$, and let $p_i$ be their positive quarter
turns. In $\R^3$ put $z=(1,1,1)/\sqrt3$ and
\[
 q_0=(1,1,-2)/1024,\quad q_1=(1,-2,1)/1024,\quad
 q_2=(103q_0+101q_1)/100 .
\]
The $q_i$ lie in $z^\perp$, have no zero coordinate and satisfy
$\norm{q_i}_1<.008$. Any two are independent and express the third
with sum of absolute coefficients at most $2.04$. For distinct $i,j,k$
the vector $q_j\pm q_k$ is never parallel to $q_i$, since the two
absolute coefficients expressing any one in terms of the others are
unequal and neither is one.

Let $t>0$ be small and put $r=27t/4$. Take as three rows the coordinate
vectors of the second summand, called the coordinate rows. Take six
further rows in three pairs, transposes of
\begin{equation}\label{eq:pairs}
 \frac{(e_i\pm t p_i,\ \pm q_i-rz/4)}{d_i(t)},\qquad
 d_i(t)=\sqrt{1+t^2+\norm{q_i}^2+r^2/16},
\end{equation}
using common signs. All rows are unit. We claim
\begin{equation}\label{eq:bounds}
 .99t\le\tau(A)\le t
\end{equation}
for all sufficiently small $t$. For the upper bound take the three
coordinate rows and both rows of any pair, tested on $(p_i,0)$.

Suppose along a sequence tending to zero that a unit vector $(u,w')$
has all five selected measurements at most $.99t$ in absolute value.
Pass to a subsequence with fixed block and a limiting unit vector.
We first eliminate all blocks nonsingular at zero.
\begin{itemize}
\item With all three coordinate rows and two distinct groups the
planar components span the plane.
\item With two coordinate rows let $h$ be the missing coordinate.
If a pair occurs, its difference detects $h$ since $q_i$ has no zero
entry, and the two planar directions are independent. If the three
rows come from three different groups, their sum before normalization
has zero planar component. Its $h$ entry is a signed sum of the
$(q_i)_h$. The three triples of entries multiplied by $102400$ are
$(100,100,204)$, $(100,-200,-99)$ and $(-200,100,-105)$.
Their smallest absolute signed sums are $4,1,5$, respectively. Thus
the three rows span the required quotient in this case too.
\item With one coordinate row, the other four rows at zero belong
to $\R^2\oplus z^\perp$. Two full pairs span that space by taking sums
and differences. For a pair $i$ and two singletons $j,k$, the rows
give the vertical directions $q_i$ and $\pm q_j\pm q_k$ by taking
a difference and using $e_i+e_j+e_k=0$. These vertical directions
are independent, and the planar projections span the plane. The
coordinate row lies outside this space.
\end{itemize}

With the three coordinate rows and a single pair $i$,
$\norm{w'}_\infty\le.99t$ and $u$ tends to $\pm p_i$. The half
difference of the two measurements gives
\[
 t|p_i\T u|\le .99t\,(d_i(t)+\norm{q_i}_1).
\]
After division by $t$ the right hand side tends to a number below one,
which is impossible.

Finally, with no coordinate row there are two full pairs $i,j$ and
one singleton $k$. At zero the two pairs span $\R^2\oplus z^\perp$,
so $u\to0$ and $w'\to\pm z$. The half differences give
$|q_l\T w'|\le .99t\,d_l(t)+o(t)$ for $l=i,j$. Use these to bound
$|q_k\T w'|$. Add the two pair averages and the singleton, before
normalization in \eqref{eq:pairs}. The planar terms cancel up to $o(t)$,
so
\[
 3r/4\le .99(3+2.04)t\max_l d_l(t)+o(t).
\]
This contradicts $3r/(4t)=81/16$ since $\max_l d_l(0)<1.001$.
This proves \eqref{eq:bounds}, in particular full spark.

Use the three signals $(r e_l,z)$ of lengths at least one. The common
datum equals $z$ on the coordinate rows and $3r/(4d_i(t))$ on both
members of pair $i$. The amplitude errors are at most
\[
 \eps=\sqrt3\,t r/2<6\tau^2 ,
\]
since the unperturbed planar inner products are $r$ or $-r/2$
and the transverse inner products have magnitude at most
$\sqrt3\,r/2$. The three signals require a ball of radius at least $r$
even modulo sign. Indeed signs allowing radius less than $r<1$ would
have to agree by the common unit component in the second summand.
In the first summand the three squared distances to any center have
average at least $r^2$. Since $\eps/\tau<r$, no decoder has the
asserted sharp error at this budget. In particular no uniform
small-noise threshold of order larger than $\tau^2$ is possible in
dimension five for the multiplier $1/\tau$.

A separate polynomial check makes the range in \eqref{eq:bounds}
explicit. Let $C=102400$ and let $M$ be any five rows multiplied
by $C$ before normalizing the six rows in \eqref{eq:pairs}. Its entries
belong to $\mathbb Z[\sqrt3][t]$. For $0<t\le10^{-6}$ all $d_i(t)<1.001$.
For every block and every corner $s$ up to reversal,
\texttt{radius/five.py} verifies
\[
 100000^2(\det M)^2-(99\cdot1001\,C)^2 t^2
                      \norm{\operatorname{adj}(M)s}^2>0.
\]
After removing the lowest power of $t$, the constant term exceeds
the sum over degrees $j>0$ of $(|a_j|+2|b_j|)10^{-6j}$ for coefficients
$a_j+b_j\sqrt3$. Integer comparisons after squaring opposite-sign terms
suffice. These 2016 checks prove the claimed lower bound on this interval
by \eqref{eq:cube}, since normalization costs a factor of at most $1.001$
in the inverse norm. They are independent of the preceding limiting
argument.

\section{Optimal design with seven rows}\label{sec:seven}

Use the budget $\max_i\norm{a_i}\le1$. Two arrays are equivalent under
signed row permutations and right orthogonal transformations. We give
a computer-assisted determination of the optimum.

\begin{theorem}\label{thm:design}
For seven rows in dimension four the maximum $t_*$ of $\tau$ satisfies
\[
 .094862714353181996<t_*<.094862714353181997.
\]
There is exactly one maximizing equivalence class. The exact optimizing
array and score are the coordinates $X,t$ of the isolated root below
for certificate 6. The Euclidean-score optimizer of \cite{Seven} has
$.09247805709366<\tau<.09247805709367$.
\end{theorem}

The proof adapts the logarithmic comparison in \cite{Seven} to signed
data at a vertex of the cube. The active inputs are prescribed signs.
This removes singular vector equations on one side of the inverse at
the cost of introducing scalar weights. We give the details to make
the certificate checks self-contained.

\subsection{A general comparison}
For the moment take any $n>m\ge2$ and use \eqref{eq:cube} to define
$\tau$. Let $X$ be full spark with unit rows $x_j\T$ and let $t=\tau(X)$.
Use $\cB$ for all $m$-sets. Suppose that for a nonempty subfamily
$\cA\subseteq\cB$ there are $s_B\in\{\pm1\}^m$, $u_B,v_B\in\R^m$,
and positive numbers $w_B,d_j$ satisfying
\begin{align}
 &X_B u_B=t s_B,\quad X_B\T v_B=t u_B,\quad
 \norm{u_B}=1,\qquad \sum_{B\in\cA}w_B=1,\label{eq:eq}\\
 &\sum_{B\in\cA:\ j\in B}w_B v_{B,j} u_B=t d_j x_j
          \quad(0\le j<n).\label{eq:force}
\end{align}
The entries of $v_B,s_B$ are indexed by $B$ in increasing order.
Multiplying \eqref{eq:force} by $x_j\T$ on the right and summing gives
\[
 R=\sum_B w_B u_B u_B\T=X\T D X,\qquad D=\diag(d_j),\qquad
 \sum_j d_j=\tr R=1 .
\]
Here and below sums with $w_B$ use $\cA$. Thus $R$ is positive definite.

For another full-spark array $Y$ with rows $y_j\T$ define
\[
 F(Y)=\sum_B w_B\sum_j d_j(x_j\T R^{-1}u_B)\,y_j\T Y_B^{-1}s_B.
\]
If $\norm{y_j}\le1$ then
\begin{equation}\label{eq:dual}
 F(Y)\le1/\tau(Y),\qquad F(X)=1/t,\qquad F'(X)=0 .
\end{equation}
Indeed let $U,W$ have columns $\sqrt{w_B}u_B$ and
$\sqrt{w_B}Y_B^{-1}s_B$. The product of $D^{1/2}X R^{-1}U$ with
its transpose is an orthogonal projection since $UU\T=R$.
Taking the Frobenius inner product with $D^{1/2}Y W$ and moving
$W\T$ to the first factor bounds $F$ by
$\norm{D^{1/2}Y}_{\rm F}\norm W_{\rm F}\le1/\tau(Y)$.
Substitute $W=U/t$ at $X$ for equality. If $H$ has rows $h_j\T$,
the inverse derivative and $u_B\T X_B^{-1}=v_B\T/t$ give
\[
 F'(X)[H]=\frac1t\sum_j d_j x_j\T h_j
       -\frac1{t^2}\sum_B w_B v_B\T H_B u_B=0
\]
by \eqref{eq:force}.

\subsection{An inequality in the logarithms of the minors}
Assume that all ordered maximal minors of $Y$ have the same signs as
those of $X$ up to a common reversal. Put $p_B(Y)=|\det Y_B|$ and
$z_B=\log(p_B(Y)/p_B(X))$. For $e=(B,i,j)$ with $B\in\cA$, $i\in B$,
$j\notin B$, put
\begin{align*}
 B'&=B-i+j,\quad q_e=(x_j\T X_B^{-1})_i,\quad
 L_e(z)=z_{B'}-z_B,\\
 c_e&=w_B d_j(x_j\T R^{-1}u_B)s_{B,i} q_e .
\end{align*}
Cramer's rule gives
\begin{equation}\label{eq:log}
 F(Y)-F(X)=\sum_e c_e(\exp L_e(z)-1).
\end{equation}
The entries for $j\in B$ are constant. We require $c_e\ge0$ term
by term. By the upper bound on row lengths and the definition of
$\tau(Y)$, each coefficient $|(y_j\T Y_B^{-1})_i|$ is at most
$1/\tau(Y)$. Exchanging the two bases gives the reciprocal bound.
In particular if $\tau(Y)\ge t$ then $L_e(z)\ge\log(t/|q_e|)$.
Choose $b_e>0$ such that
\[
 e^x\ge 1+x+b_e x^2\qquad(x\ge\log(t/|q_e|)).
\]

For each $(m-2)$-set and four other indices consider the three-term
Pl\"ucker identity. It follows from the two-dimensional determinant
identity after quotienting by the common rows. Exactly one of the
three products of absolute minors equals the sum of the other two,
with the choice fixed by the signs. Denote the corresponding pair
sums of log displacements by $A_r,B_r,C_r$ in that order. Dividing
by the largest product at $X$ gives
\[
 e^{A_r(z)}=\theta_r e^{B_r(z)}+(1-\theta_r)e^{C_r(z)}
 \quad\text{for some}\quad 0<\theta_r<1
\]
where $\theta_r$ is the first smaller product at $X$ divided by the
largest. With $M_r=A_r-\theta_r B_r-(1-\theta_r)C_r$ and $N_r=B_r-C_r$,
\begin{equation}\label{eq:gap}
 0\le M_r(z)\le N_r(z)^2/8 .
\end{equation}
Indeed $\log(1-\theta+\theta e^x)-\theta x$ vanishes to first order
at zero and its second derivative lies between zero and $1/4$.

\begin{lemma}\label{lem:criterion}
In addition to the conditions above, suppose real multipliers
$\alpha_r$ satisfy
\begin{align}
 g:=\sum_e c_e L_e&=\sum_r\alpha_r M_r,\label{eq:g}\\
 Q(z):=\sum_e b_e c_e L_e(z)^2
       -\tfrac18\sum_r\max(0,-\alpha_r)N_r(z)^2&>0
       \qquad(z\text{ nonconstant}).\label{eq:Q}
\end{align}
Then $X$ is optimal in its determinant sign class, and every optimum
of the same signs is $XO$ with $O$ orthogonal.
\end{lemma}
\begin{proof}
If $\tau(Y)\ge t$ then \eqref{eq:dual}--\eqref{eq:Q} give
$0\ge F(Y)-F(X)\ge Q(z)$, so $z$ is constant. Cramer's rule now
gives $Y=XH$ with $H$ invertible. Write $T=HH\T$. The row bounds
and active input tests give
\[
 \tr(RT)=\sum_j d_j\norm{y_j}^2\le1,\qquad
 \tr(RT^{-1})=t^2\sum_B w_B\norm{Y_B^{-1}s_B}^2\le1 .
\]
Since $T+T^{-1}-2I$ is positive semidefinite, $R$ positive definite
and $\tr R=1$, necessarily $T=I$.
\end{proof}

\subsection{Completeness in dimension four}
For seven rows of rank four, signs of maximal minors can equivalently
be specified as triple signs $\chi$ of a matrix spanning the orthogonal
complement of the column space. The factor relating a triple to its
four-set complement is $(-1)^{\sum_{i\in S}i}$ for triple $S$, up to
common sign, by completing orthonormal columns to an orthogonal matrix.
Permuting and signing rows is compatible with this correspondence up to
common sign.

We recall the enumeration from \cite{Seven}. By projecting along row
zero in rank three and signing and ordering the six other directions
in a half circle, arrange $\chi(0,i,j)=1$ for $0<i<j\le6$.
Extend by antisymmetry. For every $v$ and four other indices
$a<b<c<d$, discard any list on which
\[
 \chi(v,a,b)\chi(v,c,d),\quad -\chi(v,a,c)\chi(v,b,d),\quad
 \chi(v,a,d)\chi(v,b,c)
\]
are all equal. This is necessary by the determinant identity.
Branch over the twenty unassigned signs, testing each relation as
soon as all its signs are known. Exactly 908 lists survive.
For each certified array choose any ordered pair to be the new zero
and one. Choose their row signs. Positivity of all triples starting with
this pair forces the other signs. The triples through zero then force
the remaining order, which is checked explicitly. An overall reversal
of signs in rank three is obtained by reversing all rows. This gives
the full set of normalizations of each certificate.

\begin{table}[ht]
\centering
\caption{Optimum in each determinant sign class. Values are rounded
down to twelve decimal places, with error less than $10^{-12}$.}
\label{tab:score}
\begin{tabular}{rrrr}
\toprule
Class & Normalized lists & Active blocks & Optimum\\
\midrule
0&12&7&.079416801848\\
1&84&7&.070340127998\\
2&168&8&.079390491922\\
3&84&7&.064464309046\\
4&84&9&.083072290609\\
5&84&8&.076822248366\\
6&84&11&.094862714353\\
7&168&8&.070995828282\\
8&28&9&.088050752167\\
9&56&7&.061227821585\\
10&56&9&.080200600605\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Proof data and integer checks}\label{sec:cert}
For each class use the externally supplied active indices and corners
in the ancillary files \texttt{radius/certificates/class-00.json}
through \texttt{class-10.json}. Blocks are numbered from zero in
lexicographic order of their increasing lists. In the winning class
the active blocks are
\[
 2,\ 5,\ 8,\ 12,\ 13,\ 17,\ 20,\ 24,\ 28,\ 33,\ 34 .
\]
Fix the initial four rows of $X$ to be lower triangular by orthogonal
change of coordinates. The variables, in order, are the 22 free entries
of $X$ in row order, $t$, all $u_B$, all $v_B$, all $w_B$ in the order
of the record, and $\beta_j=td_j$ for $0\le j\le6$.
Impose the seven unit row equations, all of \eqref{eq:eq}, and the
entries of \eqref{eq:force} corresponding to free entries of $X$,
using $\beta_j$ on the right. This gives $30+9|\cA|$ equations of
degree at most three in as many variables. The missing equations hold
automatically. Let $K$ be the matrix of residuals of \eqref{eq:force}
written as rows. Then
\[
 X\T K=t\sum_B w_B u_B u_B\T-X\T\diag(\beta_j)X
\]
is symmetric. By the triangular gauge it is strictly upper triangular,
so zero. The initial block of $X$ is checked invertible, and only the
initial block of $K$ could be nonzero. Hence $K=0$.

Each proposed center and multiplier is an integer divided by $10^{60}$.
For the equation map $P$ with center $x_0$ the checker uses a closed
box of radius $\rho=10^{-40}$ in the maximum norm contained in $[-4,4]$
in every coordinate. It computes a rational approximate inverse $T$ of
the square Jacobian $J$ at $x_0$. After clearing denominators the following integer comparisons suffice.
\[
 \norm{TP(x_0)}_\infty<\rho/2,\qquad
 \sum_j|(I-TJ)_{ij}|+\rho\sum_j|T_{ij}|L_j<1/2\quad\text{for all }i .
\]
Here $L_j$ is the sum over monomials in equation $j$ of their absolute
coefficients times $0,0,2,24$ for degrees $0,1,2,3$, respectively.
Indeed the sum of absolute second partials for a degree $d\ge2$
monomial with coefficient one is at most $d(d-1)4^{d-2}$.
Thus $x\mapsto x-TP(x)$ contracts the box into itself. Also $TJ$
and $T$ are invertible. The unique fixed point is the unique root there.

For the remaining tests the checker uses outward interval arithmetic
on the lattice $10^{-60}\mathbb Z$, requiring all divisors to avoid zero.
It checks the maximal minor signs, positivity of $t,d_j,w_B$,
and positive definiteness of $R$. It checks all 35 blocks and
all eight corners up to sign. The selected active corners have the
desired norm by \eqref{eq:eq}. At every other corner $s$ it verifies
$1-t^2\norm{X_B^{-1}s}^2>0$. Thus $\tau(X)=t$ without an assumption
about the active set.

The coefficients $c_e$ are checked strictly positive. For each edge
choose $a=j/64$ with $1\le j\le1024$ satisfying
$(1+a/64)^{128}\ge q_e^2/t^2$. This ensures
$\log(t/|q_e|)\ge-a$. The function $(e^x-1-x)/x^2$ is increasing
by its integral representation $\int_0^1(1-u)e^{ux}\dd u$.
A valid $b_e$ is therefore
$((1-a/64)^{64}-1+a)/a^2$, rounded down and checked positive.

To certify the identity \eqref{eq:g}, the differential of $Y\mapsto z$
at $X$ projects bijectively from its image to the 13 coordinates of
the initial basis and its single exchanges. Indeed the signed ratios
give the 12 entries of $Y_{I^c}Y_I^{-1}$ with $I=\{0,1,2,3\}$.
These entries and the absolute determinant of $Y_I$ vary freely in
a neighborhood and determine all the other absolute minors. Both
$g$ and all $M_r$ annihilate that tangent space, by differentiating
\eqref{eq:log} using \eqref{eq:dual}, and differentiating the
Pl\"ucker equations. Thus \eqref{eq:g} need only be checked on the
other 22 coordinates. A difference supported on the omitted coordinates
and annihilating the tangent space is zero.

The 105 relations are ordered by common pair and then by the other
four indices, both lexicographically. Fix the 83 nonpivot multipliers
to their recorded values. For the indicated 22 pivot multipliers solve
the 22 equations by interval elimination. Nonzero pivots certify the
existence of an exact solution at the root and enclose its entries.
The checker additionally verifies that all residual intervals contain
zero. For \eqref{eq:Q} bound each negative part from above by using
the lower endpoint of the multiplier, and delete coordinate zero
since the form kills constants. For a symmetric interval matrix use
the hull of each pair of transposed entries and subtract the sum of
the radii in each row from the corresponding diagonal of the midpoint
matrix. This gives a lower bound in semidefinite order by
$2|uv|\le u^2+v^2$. Check positive leading principal minors by integer
elimination with exact divisions.

\begin{proof}[Proof of Theorem~\ref{thm:design}]
The program \texttt{radius/criterion.py} carries out these checks.
The eleven disjoint sets of normalizations in Table~\ref{tab:score}
exhaust the 908 surviving lists. Lemma~\ref{lem:criterion} proves
global optimality and uniqueness in each class. The box for class 6
has strictly largest $t$ and gives the stated endpoints. A deficient
array has score zero. For the last comparison \texttt{radius/compare.py}
uses the isolating box of \cite{Seven}, certificate 6 there, and evaluates
all 280 corners by intervals. Block $(0,2,3,6)$ with all positive
signs gives the upper endpoint.
\end{proof}

\section{Realizing and checking designs}\label{sec:program}
For integer directions $X_i$ the realized rows are $X_i/\sqrt{q_i}$
with $q_i=\norm{X_i}^2$. Rounding each entry of the new optimizer to
a multiple of $10^{-14}$ gives the directions in
\texttt{radius/unit-direction.json}. Independent row normalization
of these rounded rows gives
\begin{align*}
 .094862714353180&\le\tau<.094862714353181,\\
 .17930755726566&<\omega\le.17930755726567.
\end{align*}
For comparison, maximizing $\omega$ gives a value above
$.18452481556396$ by \cite{Seven}. Increasing the guaranteed radius
for individual errors here costs Euclidean stability.

For $\omega$ the program tests the shifted row Gram matrices by
congruence with $\diag(\sqrt{q_i})$, using positive definiteness
for every block at the lower endpoint and failure at block $(0,1,4,6)$
at the upper endpoint. For $\tau$ compute integer $U,d$ with
$X_B U=d I_m$, $d\ne0$. A corner has inverse image
$U\diag(\sqrt{q_i})s/d$. If $p_i=\lfloor L\sqrt{q_i}\rfloor$
by integer square root, then each component of
$U\diag(p_i)s$ differs from the corresponding exact numerator
scaled by $L$ by at most the sum of absolute entries in that row of $U$.
Square the resulting bounds on absolute values and add. Taking reciprocal
square roots with outward rounding bounds the score at the corner.
Taking the minimum gives the reported bracket.

For larger arrays \texttt{radius/channels.py} also provides the following
reduction. Write $Z=A_{B^c}A_B^{-1}$. Only blocks where the signs of
all its rows agree up to reversal need be retained, and only their
common corner up to sign need be tried. Indeed at a maximizing $x$
in \eqref{eq:cube} put $b_i=A_B^{-1}e_i$ and $r=a_j\T x$, $j\notin B$.
All $Z_{ji}\ne0$. If $r=0$, replacing $i$ by $j$ permits both
$x\pm b_i/Z_{ji}$, one of which is longer. For $r\ne0$, replacing
$i$ by a zero datum at $j$ gives
$\norm{x-r b_i/Z_{ji}}\le\norm x$, so
$r Z_{ji}\langle x,b_i\rangle>0$. Flipping corner sign $i$ also gives
$s_i\langle x,b_i\rangle>0$. This proves the rule for the cube.
The rank-four optimality verification enumerates all corners directly.

\subsection{Optimization in a prescribed sign class}
In a fixed class the candidate blocks and corners above are fixed.
For one such block write $t=1/\norm{A_B^{-1}s}$ and $u=t A_B^{-1}s$.
The differential of the score in a block direction $H$ is
$t(A_B^{-\mathsf T}u)\T H u$. The program \texttt{radius/optimize.py}
uses these derivatives with row normalization and a growing list of
inequalities. Signs of the block determinants track the side of the
singular set in the local search. After rounding the program checks
that all determinant signs stayed the same up to a global reversal.
It saves a candidate only after verifying both new scores and a strict
increase of the channel bound.

\begin{table}[ht]
\centering
\caption{Bounds for integer directions normalized to unit length.
Each entry differs from the respective score by at most $10^{-12}$.
The last column counts the corners left by the sign test.}
\label{tab:implementation}
\begin{tabular}{rrrrr}
\toprule
$m$ & Initial $\tau$ & Refined $\tau$ & Refined $\omega$ & Corners\\
\midrule
5&.042743780053&.043638115819&.089727411440&25\\
6&.025970302953&.026280628473&.060118891248&72\\
7&.021558173042&.021559084100&.054078761821&273\\
8&.005329177745&.005451720201&.013964356271&462\\
9&.004918445094&.004918445097&.013504328746&1598\\
10&.000663855114&.000734393445&.001724891122&9232\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:implementation} uses the search inputs and outputs in
\texttt{radius/refined}. These are individual feasible designs, without
an assertion of global or local optimality. At rank ten the increase
in $\tau$ is about $10.6\%$, whereas the gain at rank nine is below
$10^{-9}$ in relative terms. The rank-ten search used its iteration
budget. The scores follow from integer tests, independently of any
numerical convergence criterion.

The second checker \texttt{radius/check\_channel.py} does not use
the sign reduction. It rounds sensor lengths up for the lower bound
and down for the upper bound, at fixed integer scale. The resulting
weaker and stronger arrays bracket the score by monotonicity.
For a proposed lower bound $a$, any block of the weaker array whose
row Gram matrix strictly dominates $ma^2 I$ passes immediately by
norm comparison. The spectral test rounds the scaled shifted Gram
matrix down entrywise, subtracting its size on the diagonal. This
decreases it in semidefinite order by the row sum bound on the rounding
error. The same operation after each Schur complement gives sufficient
positive definiteness tests on all remaining restrictions.

For an unresolved block let $G$ be its exact inverse row Gram matrix
in the weaker array. If $\sum_{i,j}|G_{ij}|\le a^{-2}$ the block passes.
Otherwise test $s\T Gs$ at every corner up to reversal. The upper test
uses just one recorded corner in the stronger array. At rank ten the
second lower test passed 92,217 blocks spectrally and the remaining
161 by the absolute sums. Full enumeration without these reductions
would involve $92{,}378\cdot512=47{,}297{,}536$ corners.

\subsection{Exact recovery records}
For noisy data encoded as $b_i/\sqrt{q_i}$ with rational $b_i$ take
$H=10^{12}$ and $h_i=\lceil H\sqrt{q_i}\rceil$.
Use the rational rows $H X_i/h_i$ and data $H |b_i|/h_i$. This scaling
does not increase the noise bound and changes $\tau$ to a score $w$
in $[\tau/(1+H^{-1}),\tau]$. Its square is rational and is computed
by testing all corners. Thus the guarantee with $w$ is valid for
the normalized sensors, including the threshold $w/2$ for $m\le4$.

The decoder in \texttt{radius/decode.py} uses Section~\ref{sec:finite}.
For each signed pattern it sets $m$ independent residuals to prescribed
values $\pm r$, solves for $x$ affine in $r$ and finds the least feasible
$r\ge0$ on that line. This enumerates all vertices. At $r>0$ a vertex
has $m+1$ independent contacts on distinct rows, and some choice of
$m$ of them gives the lower endpoint. Indeed the active inequalities
in the epigraph need not all give lower endpoints for arbitrary choices
of $m$ contacts. To include a vertex it suffices that one edge from it
allows increasing $r$, which follows from the upward recession direction
as detailed below.

To see this directly, write the active inequalities for an increment
$(h,1)$ as $\alpha_i a_i\T h\le1$ with contact signs $\alpha_i$.
Here $a_i$ denotes the rational row as a column. This polyhedron in
$h$ contains zero and has no line because the active normals span.
At a vertex in $h$ at least $m$ constraints are tight. With this
choice one can increase $r$ a little along the line of $m$ equalities.
Decreasing it is impossible because the original point was a vertex.
At $r=0$ every row is a contact and the point is already a lower
endpoint. Conversely, any such endpoint is a vertex by the independent
equalities and the endpoint constraint.

The separate checker \texttt{radius/check\_decode.py} uses determinants
to enumerate every choice of $m+1$ rows and their contact signs.
The dependence of those rows fixes the residual parameter whenever the
augmented equations are independent. This also covers $r=0$ by choosing
signs with nonzero signed dependence sum. The checker tests feasibility
against every remaining row, discards duplicates, determines retention
and verifies all vertex balls. It may reverse a signal estimate once
per pattern, which suffices since the output is a class modulo sign.
The calculations depend only on integers and rationals. They certify
the worst-case bound for the specified arrays and data. They make
no assumption about a physical noise law or large-scale decoding speed.

For a reproducible example, \texttt{radius/midpoint.py} constructs two
signals using the rounded optimum. For the rational rows take a worst
inverse corner $u$ on $(0,1,4,6)$ and a vector $v$ killed by the three
other rows with $\norm v_\infty=1$. Use $v\pm u/32$ as signals.
Give the decoder the absolute measurements of $v$ on the four rows and
of $u/32$ on the complement. There are two retained patterns up to
reversal and 84 vertex balls. The result is $v$ up to sign. Both errors
are exactly $1/(32w)$, about $0.32942$. The checker verifies the
threshold, a maximum measurement error of $1/32$ in the rational
model and an error between $1/32$ and $(1+H^{-1})/32$ for the
unit rows. This is a constructed ambiguity, separate from any estimate
of average reconstruction performance.


\begin{thebibliography}{99}
\bibitem{Seven}
N. Abdul-Hadi, \emph{The optimal seven real measurements for phase
retrieval in dimension four}, preprint, 2026,
\href{https://github.com/nazeeh111/open-mathematics/blob/9c5677679da0e3060b8d138c7a6bfc33ced88936/problems/balan-wang/seven.pdf}{manuscript}.
\bibitem{Recovery}
N. Abdul-Hadi, \emph{Sharp error bounds for recovery up to sign with
unknown noise}, preprint, 2026,
\href{https://github.com/nazeeh111/open-mathematics/blob/9c5677679da0e3060b8d138c7a6bfc33ced88936/problems/balan-wang/recovery.pdf}{manuscript}.
\bibitem{AG}
R. Alaifari and P. Grohs, \emph{Phase retrieval in the general setting
of continuous frames for Banach spaces},
\href{https://arxiv.org/abs/1604.03163}{arXiv:1604.03163}.
\bibitem{BW}
R. Balan and Y. Wang, \emph{Invertibility and robustness of phaseless
reconstruction}, Appl. Comput. Harmon. Anal. \textbf{38} (2015), 469--488,
\href{https://doi.org/10.1016/j.acha.2014.07.003}{doi:10.1016/j.acha.2014.07.003}.
\bibitem{BZ}
R. Balan and D. Zou, \emph{On Lipschitz analysis and Lipschitz synthesis
for the phase retrieval problem}, Linear Algebra Appl. \textbf{496}
(2016), 152--181,
\href{https://doi.org/10.1016/j.laa.2015.12.029}{doi:10.1016/j.laa.2015.12.029}.
\end{thebibliography}
\end{document}